\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\ph}{\varphi}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Ep}{E_{+}}
\newcommand{\Ez}{E_{0}}
\newcommand{\Eg}{E_{=}}
\newcommand{\Ds}{\mathcal{D}^*}
\newcommand{\Qs}{\mathcal{Q}^*}
\newcommand{\cone}{\mathcal{C}}
\newcommand{\form}{\mathcal{A}}
\DeclareMathOperator{\dv}{div}
\DeclareMathOperator{\dist}{dist}
\newcommand{\out}[1]{\delta^+(#1)}
\newcommand{\into}[1]{\delta^-(#1)}
\newcommand{\nuc}{\nu_C}
\newcommand{\pbar}{\bar p}

\title{Queues in Tolled Traffic Equilibria Converge}
\hypersetup{pdftitle={Queues in Tolled Traffic Equilibria Converge},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study traffic with point queues in a network with one origin, one destination, constant integer tolls on the arcs and a constant inflow $u_0$ into an initially empty network. Every particle minimizes travel time plus tolls, given the behaviour of all others. For inflows strictly below the capacity $\nu_C$ of a minimum cut it was known that the queues stay bounded and that their distance to the set $\mathcal Q^*$ of optimal dual queue vectors of a static minimum cost flow problem tends to zero. It was open whether the queues can drift along $\mathcal Q^*$ for ever when this set has more than one point, and whether the results extend to $u_0=\nu_C$. We show that for every $u_0\le\nu_C$ and in every equilibrium the queues are bounded and all queues and all delays converge to one fixed vector, which is an optimal dual solution, whatever the dimension of $\mathcal Q^*$. The proof rests on a linear balance between the movement of the delays, the flow under way within the toll windows and the amounts by which arcs miss their limits. Tested with the movement itself, this balance has a positive quadratic form on one side and, in the limit, zero on the other. No rate of convergence is given, and the flow itself need not converge.
\end{abstract}

\section{Introduction}\label{sec:intro}

In the fluid model of traffic that goes back to Vickrey, every arc of a network has a free-flow time and a capacity, and traffic that wants to enter an arc faster than its capacity allows waits in a point queue. A \emph{dynamic equilibrium} (Nash flow over time) is a flow in which every infinitesimal particle takes a best route, given what all others do. We consider the version with tolls: each arc also has a constant price, and a particle minimizes the sum of its travel time and the tolls on its route.

A basic question on such a system is whether it settles down when the inflow is constant. Let $u_0$ be the inflow rate and $\nuc$ the capacity of a minimum cut between origin and destination. Without tolls the answer is known: for $u_0\le\nuc$ the queues are bounded and become constant after a finite time~\cite{cco}. With tolls two particles that enter the network at different times can meet at the same node at the same moment, one of them having paid more, and overtaking occurs. The network-wide first-in-first-out order, on which the analysis without tolls is based, is lost.

\paragraph{Previous best bounds.}
For tolled equilibria the following is proved in~\cite{src} under the assumption $u_0<\nuc$.
\begin{itemize}
\item All queues and all delays are bounded \cite[Theorem~5.1]{src}.
\item Let $\Qs$ be the set of queue vectors that occur in optimal solutions of the dual of a static minimum cost flow problem (Section~\ref{sec:model}). The distance of the vector of queueing delays to $\Qs$ tends to $0$; in particular the queues converge if $\Qs$ is a single point \cite[Theorem~5.5]{src}.
\item There is an instance with $u_0<\nuc$ in which the queues do not become constant in finite time \cite[Theorem~B.1]{src}. An instance of this kind for $u_0\ge\nuc$ was given before in~\cite{rsv}, as stated in~\cite{src}.
\end{itemize}
If $\Qs$ has more than one point, then by these results the queues could, as it is put in~\cite{src}, slowly drift towards and along the set $\Qs$ without converging. Two questions are stated as open in \cite[Section~6]{src}: do the queues always converge to a vector in $\Qs$, or can a drift along $\Qs$ happen; and do the results still hold for $u_0=\nuc$?

\paragraph{Results.}
We answer both questions. Let $q_e(\ph)$ be the queueing delay on arc $e$ and $d_v(\ph)$ the remaining cost from node $v$, both seen by the particles whose arrival time plus remaining tolls is $\ph$; the precise definitions, the dual problem~(D) and the set $\Qs$ are in Section~\ref{sec:model}.

\begin{theorem}[bounded queues]\label{thm:bounded}
Let $u_0\le\nuc$. In every tolled dynamic equilibrium all functions $q_e$ and $d_v$ are bounded.
\end{theorem}

\begin{theorem}[convergence]\label{thm:conv}
Let $u_0\le\nuc$. In every tolled dynamic equilibrium $q(\ph)$ converges, as $\ph\to\infty$, to one vector $q^\infty\in\Qs$, and $d(\ph)$ converges to one vector $d^\infty$ such that $(d^\infty,q^\infty)$ is optimal for~\textup{(D)}.
\end{theorem}

To our knowledge both statements are new for $u_0=\nuc$, and Theorem~\ref{thm:conv} is new for $u_0<\nuc$ whenever $\Qs$ has more than one point. Table~\ref{tab:cmp} compares them with the earlier results.

\begin{table}[ht]
\centering
\begin{tabular}{llll}
\toprule
& inflow & bounded & long-term behaviour\\
\midrule
no tolls, previous best bound~\cite{cco} & $u_0\le\nuc$ & yes & constant after finite time\\
tolls, previous best bound~\cite{src} & $u_0<\nuc$ & yes & distance to $\Qs$ tends to $0$\\
tolls, this paper & $u_0\le\nuc$ & yes & converge to one point of $\Qs$\\
\bottomrule
\end{tabular}
\caption{Behaviour of the queues for constant inflow $u_0$, one origin, one destination, minimum cut capacity $\nuc$.}
\label{tab:cmp}
\end{table}

If $\Qs$ is not a single point, the limit may depend on the initial phase in which the queues build up, and Theorem~\ref{thm:conv} does not say which point of $\Qs$ it is. Section~\ref{sec:examples} contains small examples. In one of them, two parallel links, a whole interval of queue vectors is stable; in another one, taken from~\cite{src}, the limit is an interior point of a segment $\Qs$ and is not reached in finite time.

\paragraph{Scope and limits.}
The theorems concern one origin, one destination, constant integer tolls and constant inflow. Finite time cannot be promised because of \cite[Theorem~B.1]{src}, and we give no rate. Only queues and delays converge: the particles may keep switching between routes of equal cost (Example~\ref{ex:flow}). The case $u_0>\nuc$, in which queues have to grow, is not covered. We use the basic regularity properties and the thin flow description of tolled equilibria from \cite[Section~3]{src}, which do not involve $\nuc$; they are collected as (F1) to (F4) in Section~\ref{sec:model}. The results of \cite[Sections~4 and~5]{src} are formulated there for $u_0<\nuc$. We need some of them for $u_0=\nuc$ too, and we therefore write out their proofs in Section~\ref{sec:potential}.

\paragraph{Overview of the proof.}
The delays change more and more slowly: the potential function of~\cite{src} can be used to show that the derivatives $d_v'$ are square integrable (Lemma~\ref{lem:l2}). This alone does not exclude an infinite slow drift. Our main tool is a \emph{balance}, obtained from flow conservation, between three things.
\begin{itemize}
\item The movement of the delay vector $d$.
\item The flow that is under way within the toll windows. Flow conservation couples the flow on an arc of toll $p_e$ at the sink times $\ph$ and $\ph+p_e$, so a change of $d$ may be paid for by a change of the amount $b_K$ of flow stored in these windows, for certain parts $K$ of the network.
\item The amounts $m_e$ by which arcs miss their limits: an arc that is saturated in the static optimum may carry less than its capacity, and an arc that is unused there may carry some flow. This happens only at times when the queue, respectively the slack, of the arc is zero.
\end{itemize}
The balance is linear. If the movement of $d$ itself is used as the test vector, the left side becomes a quadratic form equal to $\frac12\sum\nu_e(k_v-k_w)^2+\frac12u_0k_s^2$ (Lemma~\ref{lem:form}), which is positive for all movements that are possible along the optimal face.

For Theorem~\ref{thm:bounded} we assume that the delays are unbounded, rescale them to size one and pass to a limit curve. The stored amounts $b_K$ are bounded and disappear in the rescaling. The products of the $m$-terms with the movement vanish too, because an arc misses its limit only when its rescaled queue or slack is at its minimum $0$. So the quadratic form is zero, the limit curve does not move, and it cannot have reached size one.

For Theorem~\ref{thm:conv} we assume that $d$ has two different limit points, and follow $d$ on long time intervals on which it travels a fixed small distance. Now the $b_K$ count. The key lemma (Lemma~\ref{lem:key}) says that $d$ can decrease on the part $K$ only while $b_K$ is at its minimum possible value and can increase only while $b_K$ is at its maximum. After a change of the time scale, which requires a bound on the variation of $d$ (Lemma~\ref{lem:variation}), there is again a limit curve. Along it, $b_K$ is stationary whenever $d$ moves on $K$. All products vanish again, the quadratic form is zero, and $d$ cannot have moved.

\section{Model, notation and known facts}\label{sec:model}

The model is that of \cite[Section~2]{src}. Let $(V,E)$ be a finite directed graph, possibly with parallel arcs, with a source $s$ and a sink $t\ne s$. Every arc $e$ has a free-flow time $\tau_e>0$, a capacity $\nu_e>0$ and a toll $p_e\in\{0,1,2,\dots\}$ in units of time. We write $e=vw$ for an arc from $v$ to $w$, and $\out v,\into v$ for the sets of arcs that leave and enter $v$. Put $\pbar:=\sum_ep_e$.

Traffic enters at $s$ at the constant rate $u_0>0$ from time $0$ on, into an empty network. A flow over time is given by inflow and outflow rates $f_e^\pm$ of all arcs. Let $F_e^\pm$ be the cumulative flows and $z_e(\xi)=F_e^+(\xi)-F_e^-(\xi+\tau_e)$ the queue at the tail of $e$ at time $\xi$. The flow is \emph{feasible} if it satisfies flow conservation at all nodes other than $t$, with external inflow $u_0$ at $s$, and if every queue is served at rate $\nu_e$ while it is positive. A particle that enters $e$ at time $\xi$ leaves it at time $T_e(\xi)=\xi+\tau_e+z_e(\xi)/\nu_e$. Let $T_P$ be the composition of these maps along a path $P$, and let $\tilde c_v(\xi)$ be the minimum over all simple $v$-$t$ paths $P$ of $T_P(\xi)+\sum_{e\in P}p_e$. A \emph{tolled dynamic equilibrium} \cite[Definition~2.1]{src} is a feasible flow such that for every arc $e=vw$ and almost every $\xi$,
\[
f_e^+(\xi)>0\ \Longrightarrow\ \tilde c_v(\xi)=p_e+\tilde c_w(T_e(\xi)).
\]
Flow uses only nodes from which $t$ can be reached, and no arc that leaves $t$ carries flow, since $\tau_e>0$. We delete the other nodes and these arcs. This changes neither equilibria nor $\nuc$. So every node has a path to $t$, and $\out t=\emptyset$.

\paragraph{Sink times.}
Time is measured at the sink. For $\ph\in\R$ let $r_v(\ph)$ be the latest time at which a particle can leave $v$ and reach $t$ with arrival time plus tolls at most $\ph$; so $r_t(\ph)=\ph$. For $e=vw$ put
\[
q_e(\ph):=\frac{z_e(r_v(\ph))}{\nu_e},\qquad x_e(\ph):=F_e^+(r_v(\ph)),\qquad d_v(\ph):=\ph-r_v(\ph),
\]
and $\ph_0:=\tilde c_s(0)$. Thus $q_e(\ph)$ is the queueing delay on $e$ for particles that leave $v$ at time $r_v(\ph)$, and $d_v(\ph)$ is their cost from $v$ to $t$. Clearly $d_v\ge0$ and $d_t=0$. With $[a]^+:=\max\{a,0\}$ we define the \emph{slack}
\[
\sigma_e(\ph):=[\,r_v(\ph)+\tau_e-r_w(\ph-p_e)\,]^+ .
\]
An arc $e=vw$ is \emph{active} at $\ph$ if $T_e(r_v(\ph))=r_w(\ph-p_e)$.

\paragraph{Facts from~\cite{src}.}
The following statements are proved in \cite[Section~3 and Appendix~A]{src} for every tolled dynamic equilibrium, without any condition on $\nuc$. Statements on derivatives hold for almost every $\ph$.
\begin{itemize}
\item[(F1)] \cite[Lemma~3.3]{src} There are constants $0<c_1\le C_1$ with $c_1\le r_v'\le C_1$ for all $v$; the functions $r_v$ are Lipschitz continuous. The functions $x_e$ are non-decreasing and Lipschitz continuous \cite[Corollary~3.4]{src}.
\item[(F2)] \cite[Lemmas~3.2, 3.9 and~A.11]{src} For $v\ne t$ we have $r_v(\ph)=\max_{e=vw}\big(r_w(\ph-p_e)-\tau_e-q_e(\ph)\big)$, for every arc $q_e(\ph)=[r_w(\ph-p_e)-r_v(\ph)-\tau_e]^+$, and $e$ is active at $\ph$ if and only if $\sigma_e(\ph)=0$. Moreover $q_e'(\ph)=r_w'(\ph-p_e)-r_v'(\ph)$ if $q_e(\ph)>0$, and $q'_e(\ph)=0$ otherwise.
\item[(F3)] \cite[Corollary~3.8]{src} For $e=vw$ we have $0\le x_e'(\ph)\le\nu_er_w'(\ph-p_e)$. If $\sigma_e(\ph)>0$ then $x_e'(\ph)=0$, and if $q_e(\ph)>0$ then $x_e'(\ph)=\nu_er_w'(\ph-p_e)$.
\item[(F4)] \cite[Corollary~3.5]{src} For $v\ne t$ and $\ph\ge\ph_0$,
\[
\sum_{e\in\out v}x_e'(\ph)-\sum_{e\in\into v}x_e'(\ph+p_e)=u_0r_s'(\ph)\ind_{v=s}.
\]
\end{itemize}
In terms of $d$ and $\sigma$, (F2) gives for $e=vw$
\begin{equation}\label{eq:qsigma}
q_e(\ph)-\sigma_e(\ph)=d_v(\ph)-d_w(\ph-p_e)-\tau_e-p_e,\qquad q_e(\ph)\,\sigma_e(\ph)=0,
\end{equation}
and for $v\ne t$ the Bellman equation
\begin{equation}\label{eq:bellman}
d_v(\ph)=\min_{e=vw}\big(d_w(\ph-p_e)+\tau_e+p_e+q_e(\ph)\big),
\end{equation}
where the minimum is attained exactly by the active arcs.

\begin{lemma}[active paths]\label{lem:active}
Let $v\in V$ and $\ph\in\R$. Start at $(v,\ph)$ and go repeatedly from $(v',\ph')$ along any arc $e=v'w$ that is active at $\ph'$ to $(w,\ph'-p_e)$. This gives a simple path that ends at $t$.
\end{lemma}
\begin{proof}
By~\eqref{eq:bellman} every $v'\ne t$ has an active arc at $\ph'$. Along an active arc, $r_w(\ph'-p_e)=r_{v'}(\ph')+\tau_e+q_e(\ph')>r_{v'}(\ph')$. So the values $r$ increase strictly along the path while the arguments $\ph'$ do not increase. As $r_{v'}$ is increasing, no node can occur twice.
\end{proof}

\paragraph{The static problems.}
A static flow is a vector $y\in\R^E$ with $0\le y_e\le\nu_e$ and $\sum_{\out v}y_e-\sum_{\into v}y_e=u_0\ind_{v=s}$ for $v\ne t$. As in~\cite{src} we consider
\begin{align*}
\text{(P)}\quad&\min\ \sum_e(\tau_e+p_e)y_e\quad\text{over all static flows }y,\\
\text{(D)}\quad&\max\ u_0d_s-\sum_e\nu_eq_e\quad\text{subject to } d_t=0,\ q\ge0,\ d_v-d_w\le\tau_e+p_e+q_e\ \ (e=vw).
\end{align*}
(P) is feasible if and only if $u_0\le\nuc$. Since $\nu_e>0$, an optimal solution $(d,q)$ of (D) satisfies $q_e=[d_v-d_w-\tau_e-p_e]^+$. Let $\Ds$ be the set of all $d$ and $\Qs$ the set of all $q$ that occur in optimal solutions of (D). For an arbitrary $d\in\R^V$ with $d_t=0$ and a static flow $y$, weak duality reads
\begin{equation}\label{eq:weak}
u_0d_s-\sum_{e=vw}\nu_e[d_v-d_w-\tau_e-p_e]^+\ \le\ \sum_e(\tau_e+p_e)y_e ,
\end{equation}
because $u_0d_s=\sum_ey_e(d_v-d_w)$.

\paragraph{Constants.}
The letters $C$ and $c>0$ denote constants that may change from line to line and that depend on the network, on $u_0$ and possibly on the equilibrium under consideration, but not on time and not on the index $n$ of a sequence. Further dependencies are mentioned. We write $|\cdot|$ for the maximum norm of vectors, and $\Delta f:=f(\beta)-f(\alpha)$ if an interval $[\alpha,\beta]$ is given. All intervals $[\alpha,\beta]$ below lie in $[\ph_0,\infty)$.

\section{Three examples}\label{sec:examples}

\begin{example}[two parallel links, an interval of stable queues]\label{ex:links}
Let $V=\{s,t\}$ with two arcs $1,2$ from $s$ to $t$, and let $a_i:=\tau_i+p_i$ with $a_1<a_2$. The dual (D) maximizes the concave function
\[
h(d_s)=u_0d_s-\nu_1[d_s-a_1]^+-\nu_2[d_s-a_2]^+ .
\]
\emph{Inflow below the cut capacity.} Let $u_0=\nu_1<\nu_1+\nu_2=\nuc$. The slope of $h$ is $u_0$ for $d_s<a_1$, zero on $(a_1,a_2)$ and $-\nu_2$ beyond $a_2$. So
\[
\Ds=\{d_s\in[a_1,a_2]\},\qquad \Qs=\{(x,0):0\le x\le a_2-a_1\},
\]
a whole interval. Each of its points is stable in the following sense: if there is a queue of delay $x\in[0,a_2-a_1]$ on link~1, then link~1 costs $a_1+x\le a_2$, all traffic can use it, it enters at rate $\nu_1$, which is the rate at which the queue is served, and the queue stays as it is for ever. Nothing in the static problem singles out one of these values. In such a situation a drift along $\Qs$ is conceivable at first sight, and it is this that Theorem~\ref{thm:conv} excludes. If this network itself starts empty, no queue ever forms and the limit is $(0,0)$.

\emph{The critical inflow.} Let $u_0=\nu_1+\nu_2=\nuc$. Now $h$ has slope $\nu_2>0$ on $(a_1,a_2)$ and slope zero beyond $a_2$, so
\[
\Qs=\{(a_2-a_1+x,\,x):x\ge0\}
\]
is unbounded. Distance to $\Qs$ tending to zero would not even imply bounded queues here. Starting empty, all traffic uses link~1 until its queueing delay is $a_2-a_1$; in sink time, $d_s'=1-\nu_1/u_0$ during this phase. From then on both links cost $a_2$ and are used at rates $\nu_1$ and $\nu_2$, and the queues stay at $(a_2-a_1,0)$.
\end{example}

\begin{example}[an interior limit, not reached in finite time]\label{ex:echo}
The instance of \cite[Theorem~B.1]{src} has nodes $s,v,w,t$, inflow $u_0=6$ and the following arcs, with data $(\tau_e,\nu_e,p_e)$:
\[
\begin{array}{lll}
e_1=sv:\ (1,2,0), & e_2=sv:\ (1,1,1), & e_3=st:\ (\tfrac{25}4,6,0),\\
a=vw:\ (3,2,0), & b=vw:\ (1,1,1), & c=wt:\ (1,2,0).
\end{array}
\]
The static flow $y$ with $y_{e_1}=2$, $y_{e_2}=0$, $y_{e_3}=4$, $y_a=y_b=1$, $y_c=2$ is optimal: together with any $(d,q)$ below it satisfies complementary slackness. Conversely, every optimal dual solution satisfies complementary slackness with this $y$, which gives $d_s=\frac{25}4$ (from $e_3$), $d_w=1+q_c$ (from $c$), $d_v-d_w=3$ and $q_b=1$ (from $a$ and $b$), $q_{e_1}=d_s-d_v-1=\frac54-q_c$, and $d_s-d_v\le2$ from the unused arc $e_2$. So $\Qs$ is the segment
\[
q_{e_1}=\tfrac54-x,\quad q_b=1,\quad q_c=x,\quad q_{e_2}=q_{e_3}=q_a=0,\qquad \tfrac14\le x\le\tfrac54 .
\]
In the equilibrium described in the proof of \cite[Theorem~B.1]{src} the delay $q_c$ is zero up to a certain sink time $\ph_a$ and grows at rate $\frac14\,3^{1-k}$ during the $k$-th unit of time after $\ph_a$. Hence $q_c(\ph)\to\frac14\big(1+\frac13+\frac19+\cdots\big)=\frac38$. The limit, $x=\frac38$, is an interior point of the segment $\Qs$, and it is not reached in finite time.
\end{example}

\begin{example}[the flow need not converge]\label{ex:flow}
Let there be two arcs $1,2$ from $s$ to $w$ with (time, toll) equal to $(2,0)$ and $(1,1)$ and capacities at least $u_0$, and one arc $3$ from $w$ to $t$ with capacity $u_0=\nuc$. Let $g:\R\to[0,u_0]$ be measurable and $1$-periodic. Put $x_2'(\ph)=g(\ph)$ and $x_1'(\ph)=u_0-g(\ph)$ for $\ph\ge\ph_0$. Without queues both routes cost the same. In sink time the flow enters arc $3$ at rate $x_1'(\ph)+x_2'(\ph+1)=u_0-g(\ph)+g(\ph+1)=u_0$ for $\ph\ge\ph_0$ and at rate $x_2'(\ph+1)\le u_0$ for $\ph_0-1\le\ph<\ph_0$. So there are no queues, and this is an equilibrium for every such $g$.
\end{example}

\section{The delays slow down}\label{sec:potential}

This section follows \cite[Sections~4 and~5]{src}. We write the arguments out because we need them for all $u_0\le\nuc$. Let
\[
g(z):=z-1-\log z\quad(z>0),\qquad \gamma_e(\ph):=\frac{r_v'(\ph)}{r_w'(\ph-p_e)}\quad(e=vw).
\]
The function $g$ is non-negative and strictly convex, with $g(1)=g'(1)=0$. By (F1), $\gamma_e$ takes values in $[c_1/C_1,C_1/c_1]$. The potential function of~\cite{src} is
\[
\Psi(\ph):=\underbrace{u_0d_s(\ph)-\sum_e\nu_eq_e(\ph)}_{=:\Phi(\ph)}-B(\ph),\qquad B(\ph):=\sum_{e=vw}\int_\ph^{\ph+p_e}x_e'(z)\log r_w'(z-p_e)\,dz .
\]
We also use the dual objective at $d(\ph)$,
\[
\Phi_D(\ph):=u_0d_s(\ph)-\sum_{e=vw}\nu_e[d_v(\ph)-d_w(\ph)-\tau_e-p_e]^+ .
\]

\begin{lemma}\label{lem:potential}
Let $u_0\le\nuc$. Then $\Psi$ is non-decreasing and bounded on $[\ph_0,\infty)$, its derivative is
\begin{equation}\label{eq:psi}
\Psi'(\ph)=u_0r_s'(\ph)\,g\big(1/r_s'(\ph)\big)+\sum_ex_e'(\ph)\,g(\gamma_e(\ph))\quad\text{a.e.},
\end{equation}
and there is a constant $C$ with $\Phi_D(\ph)\ge-C$ for all $\ph\ge\ph_0$.
\end{lemma}
\begin{proof}
\emph{Derivative.} $\Psi$ is locally absolutely continuous. We first show
\begin{equation}\label{eq:claim4}
\nu_eq_e'=x_e'(1-\gamma_e)\quad\text{a.e.}
\end{equation}
Where $q_e>0$, we have $x_e'(\ph)=\nu_er_w'(\ph-p_e)$ and $q_e'(\ph)=r_w'(\ph-p_e)-r_v'(\ph)$, which gives the claim. Where $q_e=0$, we have $q_e'=0$ a.e., and at almost every such point with $x_e'>0$ also $\sigma_e=0$. On the set $\{q_e=\sigma_e=0\}$ the Lipschitz function $r_w(\ph-p_e)-r_v(\ph)-\tau_e$ vanishes, so its derivative is zero a.e.\ on this set, that is, $\gamma_e=1$. This proves~\eqref{eq:claim4}, and $\Phi'=u_0(1-r_s')+\sum_ex_e'(\gamma_e-1)$. For $B$ we use (F4) at every node $w\neq t$ and $\log r_t'=0$:
\begin{align*}
B'(\ph)&=\sum_{e=vw}\big(x_e'(\ph+p_e)\log r_w'(\ph)-x_e'(\ph)\log r_w'(\ph-p_e)\big)\\
&=\sum_{w\ne t}\log r_w'(\ph)\Big(\sum_{e\in\out w}x_e'(\ph)-u_0r_s'(\ph)\ind_{w=s}\Big)-\sum_{e=vw}x_e'(\ph)\log r_w'(\ph-p_e)\\
&=-u_0r_s'(\ph)\log r_s'(\ph)+\sum_ex_e'(\ph)\log\gamma_e(\ph).
\end{align*}
Subtracting, and using $1-z+z\log z=z\,g(1/z)$, we get~\eqref{eq:psi}. All terms in~\eqref{eq:psi} are non-negative, so $\Psi$ is non-decreasing.

\emph{Bounds.} For the integrand of $B$ we have $x_e'(z)\log r_w'(z-p_e)\ge0$ if $r_w'(z-p_e)\ge1$, and otherwise, by (F3), it is at least $\nu_er_w'(z-p_e)\log r_w'(z-p_e)\ge-\nu_e/\mathrm e$, since $z\log z\ge-1/\mathrm e$. So $B\ge-\frac1{\mathrm e}\sum_e\nu_ep_e$. Next, $d_v(\ph)-d_w(\ph)-\tau_e-p_e=r_w(\ph)-r_v(\ph)-\tau_e-p_e$, and with $[a]^+-[b]^+\le[a-b]^+$,
\[
\Phi-\Phi_D=\sum_{e=vw}\nu_e\Big([r_w(\ph)-r_v(\ph)-\tau_e-p_e]^+-[r_w(\ph-p_e)-r_v(\ph)-\tau_e]^+\Big)\le C_1\sum_e\nu_ep_e .
\]
As $u_0\le\nuc$, a static flow exists, and by~\eqref{eq:weak} $\Phi_D$ is bounded above. Here the inequality $u_0\le\nuc$ enters, and equality is allowed. Hence $\Psi=\Phi_D-B+(\Phi-\Phi_D)$ is bounded above. Finally, by monotonicity,
\[
\Phi_D=\Psi+B-(\Phi-\Phi_D)\ \ge\ \Psi(\ph_0)-\frac1{\mathrm e}\sum_e\nu_ep_e-C_1\sum_e\nu_ep_e .\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:l2}
Let $u_0\le\nuc$. Then $d_v'\in L^2([\ph_0+\pbar,\infty))$ for every $v\in V$, and $q_e'\in L^2([\ph_0,\infty))$ for every $e\in E$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:potential}, $\int_{\ph_0}^\infty x_e'\,g(\gamma_e)\,d\ph<\infty$ for every $e$. On $(0,C_1/c_1]$ we have $g''(z)=z^{-2}\ge(c_1/C_1)^2$, so $g(z)\ge c(z-1)^2$ on the range of $\gamma_e$. Where $q_e>0$ we have $x_e'\ge\nu_ec_1$ and $|q_e'(\ph)|=r_w'(\ph-p_e)|1-\gamma_e(\ph)|\le C_1|1-\gamma_e(\ph)|$; elsewhere $q_e'=0$ a.e. Hence $\int_{\ph_0}^\infty|q_e'|^2<\infty$.

For an arc $e=vw$ the function
\[
\ph\mapsto r_v(\ph)+\tau_e+q_e(\ph)-r_w(\ph-p_e)=\sigma_e(\ph)
\]
is Lipschitz continuous and vanishes on the closed set $A_e$ of all $\ph$ at which $e$ is active. At almost every point of $A_e$ its derivative therefore exists and is zero, that is, as $r'=1-d'$,
\begin{equation}\label{eq:dprime}
d_v'(\ph)=d_w'(\ph-p_e)+q_e'(\ph)\qquad\text{for almost every }\ph\in A_e .
\end{equation}
Let $N$ be the union, over all $e$, of the null sets where~\eqref{eq:dprime} fails on $A_e$ or where one of the derivatives in it does not exist. Let $N'$ be the union of the translates $N+\pi$ over all sums $\pi$ of tolls of subsets of $E$. It is again a null set, since there are finitely many such $\pi$. If several arcs are active at the same point of $\R\setminus N$, then~\eqref{eq:dprime} holds for each of them, so it does not matter which one is used. We fix an order of the arcs and always take the first active one; this makes the choice measurable, because the sets $A_e$ are closed.

Let $\ph\notin N'$. Follow the path of Lemma~\ref{lem:active} from $(v,\ph)$ with this choice. It is simple, so its time arguments are of the form $\ph-\pi$ with $\pi$ as above, none of them lies in $N$, and it ends at $t$, where $d_t'=0$. Applying~\eqref{eq:dprime} along the path gives
\[
|d_v'(\ph)|\ \le\ \sum_{e}\sum_{\pi}|q_e'(\ph-\pi)| ,
\]
a finite sum of functions in $L^2([\ph_0+\pbar,\infty))$.
\end{proof}

For $L>0$ put $\omega_L(\ph):=\int_{\ph-L}^{\ph+L}\sum_v|d_v'(\xi)|\,d\xi$. By Lemma~\ref{lem:l2} and the Cauchy--Schwarz inequality,
\begin{equation}\label{eq:omega}
\omega_L(\ph)\to0\quad(\ph\to\infty)\qquad\text{for every fixed }L .
\end{equation}
Boundedness of the queues was not used for~\eqref{eq:omega}. If queues are bounded, limit points are optimal; for $u_0<\nuc$ this is \cite[Theorem~5.4]{src}.

\begin{lemma}\label{lem:limits}
Let $u_0\le\nuc$ and let $d$ be bounded. Let $\ph_n\to\infty$ and $d(\ph_n)\to\bar d$. Then $q_e(\ph_n)\to\bar q_e:=[\bar d_v-\bar d_w-\tau_e-p_e]^+$ for every $e=vw$, and $(\bar d,\bar q)$ is optimal for~\textup{(D)}. Consequently $\dist(d(\ph),\Ds)\to0$ as $\ph\to\infty$.
\end{lemma}
\begin{proof}
By~\eqref{eq:omega}, $d(\ph_n+\xi)\to\bar d$ uniformly for $\xi$ in a bounded set. With~\eqref{eq:qsigma}, $q_e(\ph_n+\xi)\to\bar q_e$ and $\sigma_e(\ph_n+\xi)\to\bar\sigma_e:=[\tau_e+p_e-\bar d_v+\bar d_w]^+$ in the same sense. Clearly $(\bar d,\bar q)$ is feasible for (D). For $h>0$ let $y^{n,h}_e:=\frac1h\int_{\ph_n}^{\ph_n+h}x_e'$. For fixed $h$ these vectors are bounded; let $y^h$ be a limit point for $n\to\infty$. By (F3),
\[
0\le h\,y_e^{n,h}\le\nu_e\int_{\ph_n}^{\ph_n+h}(1-d_w'(\ph-p_e))\,d\ph=\nu_e(h+o(1)),
\]
so $0\le y_e^h\le\nu_e$. Integrating (F4) and using $\int_{\ph_n}^{\ph_n+h}x_e'(\ph+p_e)\,d\ph=h\,y_e^{n,h}+O(p_e)$ we see that the conservation equation at $v\ne t$ holds for $y^h$ up to an error $C/h$. If $\bar q_e>0$, then $q_e>0$ on $[\ph_n,\ph_n+h]$ for large $n$, equality holds in the upper bound of (F3), and $y_e^h=\nu_e$. If $\bar\sigma_e>0$, then $\sigma_e>0$ on this interval for large $n$, and $y_e^h=0$. A limit point $\bar y$ of $y^h$ for $h\to\infty$ is a static flow with $\bar y_e=\nu_e$ if $\bar q_e>0$ and $\bar y_e=0$ if $\bar d_v-\bar d_w<\tau_e+p_e+\bar q_e$. So $\bar y$ and $(\bar d,\bar q)$ satisfy complementary slackness and both are optimal. The last statement follows because $d$ is bounded.
\end{proof}

\section{The balance and its quadratic form}\label{sec:balance}

In this section we fix a partition $E=\Ep\cup\Ez\cup\Eg$ and an acyclic static flow $y$ (the arcs with $y_e>0$ contain no directed cycle) such that
\begin{equation}\label{eq:y}
y_e=\nu_e\ \ (e\in\Ep),\qquad y_e=0\ \ (e\in\Ez).
\end{equation}
Later, $\Ep$ consists of arcs that can carry a queue in the static picture, $\Ez$ of arcs that can have slack, and $\Eg$ of the remaining ones. Let
\[
\mathcal L:=\{k\in\R^V:\ k_t=0,\ k_v=k_w\text{ for every }vw\in\Eg\}.
\]
A \emph{component} $K$ is the node set of a connected component of the undirected graph $(V,\Eg)$. A vector $k\in\mathcal L$ is constant on each component; we write $k_K$ for its value. Let $K_t$ be the component of $t$; on it $k=0$. We put $s_e:=1$ for $e\in\Ep$ and $s_e:=-1$ for $e\in\Ez$, and for $e=vw\in\Ep\cup\Ez$
\[
\zeta_e(k):=s_e(k_v-k_w).
\]

\paragraph{Missed limits.}
For $e=vw\in\Ep\cup\Ez$ let $m_e$ be the function on $[\ph_0,\infty)$ with $m_e(\ph_0)=0$ and
\[
m_e'(\ph)=\begin{cases}\nu_er_w'(\ph-p_e)-x_e'(\ph),&e\in\Ep,\\ x_e'(\ph),&e\in\Ez.\end{cases}
\]
By (F1) and (F3), $0\le m_e'\le C$, and for almost every $\ph$,
\begin{equation}\label{eq:mzero}
m_e'(\ph)>0\ \Longrightarrow\ q_e(\ph)=0\ \ (e\in\Ep),\qquad \sigma_e(\ph)=0\ \ (e\in\Ez).
\end{equation}

\paragraph{Window flow.}
For a function $z$ with values $z_e(\ph)$, $e\in\Eg$, and a node $v$ put
\begin{equation}\label{eq:div}
\dv_vz(\ph):=\sum_{e\in\out v\cap\Eg}z_e(\ph)-\sum_{e\in\into v\cap\Eg}z_e(\ph+p_e).
\end{equation}
For vectors, such as the static flow $y$, this is the usual divergence on the arcs of $\Eg$. For a component $K$ let
\[
b_K(\ph):=\sum_{e\in\Eg\text{ inside }K}\int_\ph^{\ph+p_e}x_e'(\xi)\,d\xi ,\qquad 0\le b_K\le C .
\]
Every arc of $\Eg$ with one end in $K$ has both ends in $K$. Hence, summing~\eqref{eq:div} over $v\in K$,
\begin{equation}\label{eq:bprime}
b_K'=-\sum_{v\in K}\dv_vx',\qquad \sum_{v\in K}\dv_vy=0 .
\end{equation}

\paragraph{The balance.}
Let $v\ne t$ and $\ph\ge\ph_0$. We insert $r'=1-d'$ and the definition of $m_e$ into (F4). For $e=uv\in\into v\cap\Ep$ we have $x_e'(\ph+p_e)=\nu_er_v'(\ph)-m_e'(\ph+p_e)$. Subtracting the conservation equation of $y$ we get
\begin{multline}\label{eq:local}
\dv_vx'(\ph)-\dv_vy=\sum_{e=vw\in\out v\cap\Ep}\nu_ed_w'(\ph-p_e)-\sum_{e\in\into v\cap\Ep}\nu_ed_v'(\ph)-u_0d_s'(\ph)\ind_{v=s}\\
+\sum_{e\in\out v\setminus\Eg}s_em_e'(\ph)-\sum_{e\in\into v\setminus\Eg}s_em_e'(\ph+p_e).
\end{multline}
For $k,h\in\R^V$ with $k_t=h_t=0$ define the bilinear form
\[
\form(k,h):=\sum_{e=vw\in\Ep}\nu_eh_w(k_w-k_v)+u_0k_sh_s .
\]
Let $k\in\mathcal L$. We multiply~\eqref{eq:local} by $k_v$, sum over $v\neq t$ and integrate over $[\alpha,\beta]$. By~\eqref{eq:bprime} the left side gives $-\sum_Kk_K\Delta b_K$, where $K_t$ does not contribute because $k=0$ there. Therefore
\begin{equation}\label{eq:balance}
\form(k,\Delta d)=\sum_Kk_K\,\Delta b_K+\sum_{e=vw\notin\Eg}s_e\big(k_v\,\Delta m_e-k_w\,\Delta m_e(\cdot+p_e)\big)+R,
\end{equation}
where $\Delta m_e(\cdot+p_e):=m_e(\beta+p_e)-m_e(\alpha+p_e)$ and
\[
R=\sum_{e=vw\in\Ep}\nu_ek_v\big(\Delta d_w(\cdot-p_e)-\Delta d_w\big),\qquad |R|\le C|k|\big(\omega_{\pbar}(\alpha)+\omega_{\pbar}(\beta)\big).
\]
Since $|d_w(\ph-p_e)-d_w(\ph)|\le C$ and $|m_e(\ph+p_e)-m_e(\ph)|\le C$, we also have the coarser form
\begin{equation}\label{eq:coarse}
\form(k,\Delta d)=\sum_Kk_K\,\Delta b_K+\sum_{e\notin\Eg}\zeta_e(k)\,\Delta m_e+O(|k|),\qquad k\in\mathcal L .
\end{equation}

\begin{lemma}\label{lem:form}
For $k\in\mathcal L$,
\[
\form(k,k)=\frac12\sum_{vw=e\in\Ep}\nu_e(k_v-k_w)^2+\frac12u_0k_s^2 .
\]
\end{lemma}
\begin{proof}
We have $k_w(k_w-k_v)=\frac12(k_w-k_v)^2+\frac12(k_w^2-k_v^2)$. Since $y$ is a static flow of value $u_0$ and $k_t=0$, $\sum_{e=vw}y_e(k_v^2-k_w^2)=u_0k_s^2$. In this sum the arcs of $\Eg$ contribute $0$, as $k_v=k_w$, the arcs of $\Ez$ contribute $0$, as $y_e=0$, and on $\Ep$ we have $y_e=\nu_e$. So $\frac12\sum_{\Ep}\nu_e(k_w^2-k_v^2)=-\frac12u_0k_s^2$, and adding $u_0k_s^2$ gives the formula.
\end{proof}

We call a node $v$ \emph{non-idle} if there is a directed path from $v$ to $t$ with all arcs in $\Ep\cup\Eg$, and \emph{idle} otherwise. The node $t$ is non-idle.

\begin{lemma}\label{lem:idle}
\begin{enumerate}
\item[(i)] If $k\in\mathcal L$ and $\form(k,k)=0$, then $k_v=0$ for all non-idle $v$.
\item[(ii)] The source $s$ and both ends of every arc of $\Ep$ are non-idle. Hence $\form(k,h)$ does not depend on the values of $k$ and $h$ at idle nodes, and every arc that leaves an idle node is in $\Eg\cup\Ez$.
\item[(iii)] There is $c>0$ with $\form(k,k)\ge c\max\{|k_v|^2: v\text{ non-idle}\}$ for all $k\in\mathcal L$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) By Lemma~\ref{lem:form}, $k_v=k_w$ for $vw\in\Ep$, and the same holds on $\Eg$. Follow a path to $t$, where $k_t=0$.
(ii) Since $y$ is acyclic, it is a sum of flows along $s$-$t$ paths. On these paths $y>0$, so their arcs are in $\Ep\cup\Eg$. As $u_0>0$ and $y_e=\nu_e>0$ on $\Ep$, the source and every arc of $\Ep$ lie on such a path.
(iii) By Lemma~\ref{lem:form} and (ii), $k\mapsto\form(k,k)$ is a non-negative quadratic form on $\mathcal L$ that depends only on the non-idle coordinates of $k$, and by (i) it is zero only if they vanish. So it is positive definite on the image of $\mathcal L$ under the projection to these coordinates.
\end{proof}

\section{Proof of Theorem~\ref{thm:bounded}}\label{sec:bounded}

Let $u_0\le\nuc$. Static flows exist, and removing directed cycles from one of them we get an acyclic one. Put
\[
\cone:=\Big\{k\in\R^V:\ k_t=0,\ u_0k_s-\sum_{e=vw}\nu_e[k_v-k_w]^+\ge0\Big\}.
\]
This is a closed convex cone, as the function in the definition is concave and positively homogeneous. It describes the directions in which the dual objective does not decrease to $-\infty$.

\paragraph{The partition.}
Let $k\in\cone$ and let $y$ be any static flow. Then
\[
u_0k_s=\sum_{e=vw}y_e(k_v-k_w)\le\sum_{e=vw}\nu_e[k_v-k_w]^+\le u_0k_s ,
\]
so equality holds everywhere, and
\begin{equation}\label{eq:cone}
k_v>k_w\ \Rightarrow\ y_e=\nu_e,\qquad k_v<k_w\ \Rightarrow\ y_e=0\qquad(e=vw,\ k\in\cone,\ y\text{ a static flow}).
\end{equation}
Define
\[
\Ep:=\{vw: k_v>k_w\text{ for some }k\in\cone\},\qquad \Ez:=\{vw:k_v<k_w\text{ for some }k\in\cone\},
\]
and let $\Eg$ be the rest. By~\eqref{eq:cone} $\Ep$ and $\Ez$ are disjoint, and~\eqref{eq:y} holds for every static flow; we fix an acyclic one. So Section~\ref{sec:balance} applies. By definition $\cone\subseteq\mathcal L$, and $\zeta_e\ge0$ on $\cone$ for all $e\in\Ep\cup\Ez$. Adding up one witness for each arc of $\Ep\cup\Ez$ we obtain $k^*\in\cone$ with $\zeta_e(k^*)>0$ for all $e\in\Ep\cup\Ez$.

\paragraph{Rescaling.}
Suppose that $d$ is unbounded on $[\ph_0,\infty)$. Let $R_n\to\infty$ with $R_n>\max_vd_v(\ph_0)$, let $\ph_n$ be the first time $\ph\geq\ph_0$ with $\max_vd_v(\ph)=R_n$, and $J_n:=[\ph_0,\ph_n]$. In this section, $o(1)$ stands for quantities that tend to $0$ as $n\to\infty$, uniformly on $J_n$. On $J_n$ the vector $\kappa:=d(\ph)/R_n$ lies in $[0,1]^V$. By Lemma~\ref{lem:potential} and $[a]^+\le[a-b]^++b$ for $b\ge0$,
\[
u_0\kappa_s-\sum_{e=vw}\nu_e[\kappa_v-\kappa_w]^+\ge-C/R_n .
\]
By compactness of $[0,1]^V$ it follows that
\begin{equation}\label{eq:nearcone}
\dist\big(d(\ph)/R_n,\ \cone\big)=o(1).
\end{equation}

\paragraph{Bound on the missed limits.}
Let $M:=\sum_{e\notin\Eg}m_e$. We use~\eqref{eq:coarse} with $k=k^*$, $\alpha=\ph_0$ and $\beta=\ph\in J_n$. The $b_K$ are bounded and $|\Delta d|\le CR_n$, so $\sum_e\zeta_e(k^*)m_e(\ph)\le CR_n$ and
\[
M(\ph)\le CR_n\qquad(\ph\in J_n).
\]
Put $S(\ph):=M(\ph)/R_n$. This is a continuous non-decreasing map from $J_n$ onto an interval $[0,S_n]$ with $S_n\le C$. If $S(\ph)=S(\ph')$, then $m_e(\ph)=m_e(\ph')$ for all $e$, since each $m_e$ is non-decreasing. So $m_e/R_n$ is a function of $S$, and it is $1$-Lipschitz.

\paragraph{Idle nodes.}
Let $v$ be idle, and let $W(v)$ be the set of non-idle nodes $w$ that can be reached from $v$ on a path whose nodes before $w$ are all idle. It is not empty since $t$ is non-idle. We claim
\begin{equation}\label{eq:min}
\frac{d_v(\ph)}{R_n}=\min_{w\in W(v)}\frac{d_w(\ph)}{R_n}+o(1).
\end{equation}
For the lower bound follow an active path from $(v,\ph)$ to $t$ (Lemma~\ref{lem:active}) up to its first non-idle node $w$. By~\eqref{eq:bellman}, $d_v(\ph)\ge d_w(\ph-\pi)$ with some $0\le\pi\le\pbar$, and $d_w(\ph-\pi)\ge d_w(\ph)-C$. For the upper bound, all arcs $e=v'w'$ that leave idle nodes are in $\Eg\cup\Ez$ (Lemma~\ref{lem:idle}(ii)), where $k_{v'}-k_{w'}\le0$ for $k\in\cone$. By~\eqref{eq:qsigma} and~\eqref{eq:nearcone} their queues satisfy $q_e(\ph)/R_n=o(1)$, and~\eqref{eq:bellman} gives $d_{v'}(\ph)/R_n\le d_{w'}(\ph)/R_n+o(1)$. Apply this along the path from $v$ to $w$.

\paragraph{A modulus of continuity.}
Let $\ph,\ph'\in J_n$ and $h:=(d(\ph)-d(\ph'))/R_n$. By~\eqref{eq:nearcone} there is $k\in\mathcal L$ with $|h-k|=o(1)$. By~\eqref{eq:min} the idle coordinates of $h$ are bounded by the largest non-idle one plus $o(1)$, so $|k|\le a+o(1)$, where $a:=\max\{|k_v|:v\text{ non-idle}\}$. We divide~\eqref{eq:coarse}, for this $k$ and the interval between $\ph'$ and $\ph$, by $R_n$ and get
\[
\form(k,k)=\form(k,h)+o(1)=\sum_{e\notin\Eg}\zeta_e(k)\frac{m_e(\ph)-m_e(\ph')}{R_n}+o(1)\le C|k|\,|S(\ph)-S(\ph')|+o(1).
\]
With Lemma~\ref{lem:idle}(iii), $c\,a^2\le C a\,|S(\ph)-S(\ph')|+o(1)$, and therefore
\begin{equation}\label{eq:modulus}
\frac{|d(\ph)-d(\ph')|}{R_n}\le C|S(\ph)-S(\ph')|+o(1)\qquad(\ph,\ph'\in J_n).
\end{equation}

\paragraph{The limit curve.}
For every $S\in[0,S_n]$ choose a time $\ph\in J_n$ with $S(\ph)=S$, with $\ph=\ph_n$ for $S=S_n$, and put $d^n(S):=d(\ph)/R_n$. By~\eqref{eq:modulus} another choice changes $d^n(S)$ by $o(1)$ only, and $|d^n(S)-d^n(S')|\le C|S-S'|+o(1)$. We pass to a subsequence with $S_n\to S_\infty$. If $S_\infty=0$, then~\eqref{eq:modulus} with $\ph=\ph_n$, $\ph'=\ph_0$ gives $1=\max_vd_v(\ph_n)/R_n=o(1)$, a contradiction. So $S_\infty>0$. The functions $d^n$ need not be continuous, but their modulus of continuity is that of a Lipschitz function up to an error that vanishes as $n\to\infty$. Choosing a subsequence that converges on a countable dense set we obtain, as in the theorem of Arzel\`a and Ascoli, Lipschitz functions $d(S)$ and $m_e(S)$ on $[0,S_\infty]$ such that
\[
d^n\to d(\cdot),\qquad m_e/R_n\to m_e(\cdot)
\]
uniformly on compact subsets of $[0,S_\infty)$, and $d^n(S_n)\to d(S_\infty)$. We have $d(S)\in\cone$ for all $S$, $d(0)=0$ because $d(\ph_0)/R_n\to0$, and $\max_vd_v(S_\infty)=1$. The functions $m_e(S)$ are non-decreasing. Dividing~\eqref{eq:coarse} by $R_n$ and passing to the limit,
\begin{equation}\label{eq:limitA}
\form\big(k,d(S)-d(S')\big)=\sum_{e\notin\Eg}\zeta_e(k)\big(m_e(S)-m_e(S')\big)\qquad(k\in\mathcal L).
\end{equation}

\paragraph{The limit curve does not move.}
Let $S\in(0,S_\infty)$ be a point at which all these functions are differentiable; almost every $S$ is such a point. Derivatives with respect to $S$ are denoted by a dot. As $\cone\subseteq\mathcal L$, we have $\dot d(S)\in\mathcal L$, and~\eqref{eq:limitA} gives
\begin{equation}\label{eq:zeroA}
\form(\dot d,\dot d)=\sum_{e\notin\Eg}\dot m_e\,\dot z_e,\qquad z_e(S):=\zeta_e(d(S))\ge0 .
\end{equation}
We show that every summand is zero. Let $\dot m_e(S)>0$ and $\delta>0$. Then $m_e(S+\delta)>m_e(S-\delta)$, so for large $n$ there is a set of positive measure of times $\ph\in J_n$ with $|S(\ph)-S|\le\delta$ and $m_e'(\ph)>0$. Let $\ph$ be one for which~\eqref{eq:mzero} holds. For $e=vw\in\Ep$ then $q_e(\ph)=0$ and, by~\eqref{eq:qsigma}, $d_v(\ph)-d_w(\ph)\le C$. For $e\in\Ez$ we have $\sigma_e(\ph)=0$ and $d_v(\ph)-d_w(\ph)\ge-C$. In both cases $\zeta_e(d(\ph)/R_n)\le C/R_n$. Letting first $n\to\infty$ and then $\delta\to0$ we get $z_e(S)\le0$. So $z_e$ has a minimum at the interior point $S$, and $\dot z_e(S)=0$.

Hence $\form(\dot d,\dot d)=0$ almost everywhere. By Lemma~\ref{lem:idle}(i), $\dot d_v=0$ a.e.\ for non-idle $v$, so $d_v(S)=d_v(0)=0$ for all $S$. By~\eqref{eq:min} in the limit, $d_v(S)=0$ for idle $v$ too. This contradicts $\max_vd_v(S_\infty)=1$.

So $d$ is bounded on $[\ph_0,\infty)$. If $q_e(\ph)>0$, then $q_e(\ph)\le d_v(\ph)$ by~\eqref{eq:qsigma} and $d_w\ge0$; thus $q_e$ is bounded there as well. For $\ph\le\ph_0$ all functions are continuous, and for $\ph$ so small that all $r_v(\ph)\leq 0$ there are no queues and $d_v(\ph)$ is the cost of a cheapest path in the empty network. This proves Theorem~\ref{thm:bounded}. \qed

\begin{remark}[the critical inflow]
For $u_0<\nuc$ there is a static flow with $y_e<\nu_e$ on all arcs, and $\Ep$ is empty by~\eqref{eq:cone}. In this case boundedness follows directly from $\Phi_D\ge-C$, which is the argument of \cite[Theorem~5.1]{src}. For $u_0=\nuc$ the cone $\cone$ contains, for every minimum cut, the indicator vector of its source side, $\Ep$ contains all arcs of the cut, and a lower bound on the dual objective alone does not bound $d$, as Example~\ref{ex:links} shows.
\end{remark}

\section{Set-up for the proof of Theorem~\ref{thm:conv}}\label{sec:setup}

From now on $u_0\le\nuc$, and by Theorem~\ref{thm:bounded} $d$ and $q$ are bounded. So Lemma~\ref{lem:limits} applies, and $\Ds\ne\emptyset$.

\paragraph{The partition.}
For $d\in\Ds$ and $e=vw$ put $q_e(d):=[d_v-d_w-\tau_e-p_e]^+$ and $\sigma_e(d):=[\tau_e+p_e-d_v+d_w]^+$. Let
\[
\Ep:=\{e:q_e(d)>0\text{ for some }d\in\Ds\},\qquad\Ez:=\{e:\sigma_e(d)>0\text{ for some }d\in\Ds\},
\]
and let $\Eg$ be the rest. By complementary slackness every optimal solution $y$ of (P) has $y_e=\nu_e$ on $\Ep$ and $y_e=0$ on $\Ez$. So the two sets are disjoint. By the strict complementarity theorem of linear programming there are an optimal $y^\circ$ and $d^*\in\Ds$ with
\[
q_e(d^*)>0\ (e\in\Ep),\qquad\sigma_e(d^*)>0\ (e\in\Ez),\qquad0<y_e^\circ<\nu_e\ (e\in\Eg).
\]
All costs $\tau_e+p_e$ are positive, so $y^\circ$ is acyclic, and Section~\ref{sec:balance} applies with $y=y^\circ$.

Every arc $e\in\Ep\cup\Eg$ has $y_e^\circ>0$ and lies on an $s$-$t$ path with $y^\circ>0$. So all nodes that touch such an arc are non-idle, and an idle node is a component by itself all of whose arcs are in $\Ez$.

On $\Eg$ we have $d_v-d_w=\tau_e+p_e$ for all $d\in\Ds$. Hence
\begin{equation}\label{eq:faces}
d-d'\in\mathcal L\qquad(d,d'\in\Ds).
\end{equation}
For $d\in\Ds$ let $z_e(d):=q_e(d)$ if $e\in\Ep$ and $z_e(d):=\sigma_e(d)$ if $e\in\Ez$. Since $\sigma_e(d)=0$ on $\Ep$ and $q_e(d)=0$ on $\Ez$, we have $z_e(d)=s_e(d_v-d_w-\tau_e-p_e)\ge0$, and
\begin{equation}\label{eq:affine}
z_e(d)-z_e(d')=\zeta_e(d-d')\qquad(d,d'\in\Ds).
\end{equation}
We also write $z_e(\ph)$ for $q_e(\ph)$ if $e\in\Ep$ and for $\sigma_e(\ph)$ if $e\in\Ez$. By Lemma~\ref{lem:limits}, \eqref{eq:omega} and~\eqref{eq:qsigma}, as $\ph\to\infty$,
\begin{equation}\label{eq:smallq}
q_e(\ph)\to0\ \text{ for }e\in\Eg\cup\Ez,\qquad \sigma_e(\ph)\to0\ \text{ for }e\in\Eg\cup\Ep .
\end{equation}

\paragraph{Extreme window flows.}
For a component $K\ne K_t$ let $Y_K$ be the set of vectors $y=(y_e)$ on the arcs of $\Eg$ inside $K$ with $0\le y_e\le\nu_e$ and $\dv_vy=\dv_vy^\circ$ for $v\in K$. Let $lo_K$ and $hi_K$ be the minimum and the maximum of $\sum_ep_ey_e$ over $Y_K$. As $y^\circ$ satisfies all inequalities strictly, $lo_K<hi_K$ holds if and only if some undirected cycle in $K$ has a non-zero signed sum of tolls. We call $K$ \emph{non-trivial} in this case and \emph{trivial} otherwise. If $K$ is trivial, there are numbers $\pi_v$ with $p_e=\pi_v-\pi_w$ for all arcs $e=vw\in\Eg$ in $K$. An idle node is a trivial component with $b_K=lo_K=hi_K=0$.

\paragraph{The intervals $I_n$.}
Let $\Omega$ be the set of limit points of $d(\ph)$ for $\ph\to\infty$. It is compact and, by Lemma~\ref{lem:limits}, contained in $\Ds$. Theorem~\ref{thm:conv} follows if $\Omega$ is a single point $d^\infty$: then $d(\ph)\to d^\infty\in\Ds$, and $q(\ph)\to q(d^\infty)\in\Qs$ by Lemma~\ref{lem:limits}.

\emph{Suppose from now on that $\Omega$ has at least two points.} Fix one of them, $\bar d$. Choose $\rho>0$ such that
\begin{itemize}
\item some point of $\Omega$ has distance more than $\rho$ from $\bar d$;
\item for every $e\in\Ep\cup\Ez$ with $z_e(\bar d)>0$ we have $z_e(\ph)>0$ for all large $\ph$ with $|d(\ph)-\bar d|\le2\rho$;
\item $\rho\le\rho_0$, where $\rho_0>0$ is a constant that depends only on the network and $u_0$ and is fixed in the proof of Lemma~\ref{lem:variation}.
\end{itemize}
The second condition can be met by~\eqref{eq:qsigma} and~\eqref{eq:omega}. There are times $\ph_1^n\to\infty$ with $d(\ph_1^n)\to\bar d$. Let $\ph_2^n$ be the first time after $\ph_1^n$ with $|d(\ph_2^n)-\bar d|=\rho$, and
\[
I_n:=[\ph_1^n,\ph_2^n].
\]
By~\eqref{eq:omega} the length of $I_n$ tends to infinity. For $\Lambda>0$ let $I_n^{\Lambda}$ be the set of all points at distance at most $4\Lambda$ from $I_n$. For fixed $\Lambda$ and large $n$ we have $|d-\bar d|\le2\rho$ on $I_n^\Lambda$. From now on $o(1)$ stands for quantities that tend to zero as $n\to\infty$, with everything else fixed, uniformly on $I_n^\Lambda$.

\begin{lemma}\label{lem:total}
There is a constant $C_2$, independent of $n$ and $\Lambda$, such that for every $\Lambda$ and all large $n$ the increase of $\sum_{e\notin\Eg}m_e$ on $I_n^{\Lambda}$ is at most $C_2$.
\end{lemma}
\begin{proof}
If $z_e(\bar d)>0$, then $z_e>0$ on $I_n^\Lambda$ for large $n$, and $m_e$ is constant there by~\eqref{eq:mzero}. Let $k:=d^*-\bar d$, which is in $\mathcal L$ by~\eqref{eq:faces}. If $z_e(\bar d)=0$, then $\zeta_e(k)=z_e(d^*)>0$ by~\eqref{eq:affine}. In~\eqref{eq:coarse} with this $k$ the left side and the terms with $b_K$ are bounded, so $\sum_{e:\,z_e(\bar d)=0}z_e(d^*)\,\Delta m_e\le C$.
\end{proof}

\begin{lemma}\label{lem:window}
There is a constant $L_0$ such that for every component $K\ne K_t$ and all $\ph\in I_n$
\[
lo_K-\eps_n(\ph)\le b_K(\ph)\le hi_K+\eps_n(\ph),
\]
where $\eps_n(\ph)=C\big(\omega_{L_0}(\ph)+\sum_{e\notin\Eg}(m_e(\ph+L_0)-m_e(\ph-L_0))\big)$. If $K$ is trivial, then exactly
\begin{equation}\label{eq:trivial}
b_K(\ph)=lo_K+\sum_{v\in K}\int_\ph^{\ph+\pi_v}\big(\dv_vx'(\xi)-\dv_vy^\circ\big)\,d\xi .
\end{equation}
\end{lemma}
\begin{proof}
For $\pi\in\R^K$ and an arc $e=vw\in\Eg$ in $K$ let $c_e:=p_e-\pi_v+\pi_w$. For $y\in Y_K$ we have $\sum_ep_ey_e=\sum_ec_ey_e+\sum_v\pi_v\dv_vy$. By linear programming duality there is a $\pi$ with
\[
lo_K=\sum_{v\in K}\pi_v\dv_vy^\circ+\sum_e\nu_e\min\{0,c_e\}.
\]
Put $B_K(\ph):=\sum_{e=vw}\int_{\ph+\pi_v}^{\ph+\pi_w+p_e}x_e'$, an oriented integral over an interval of signed length $c_e$. If $c_e\ge0$, the term is non-negative. If $c_e<0$, then by (F3) it is at least $-\nu_e\int_{\ph+\pi_w+p_e}^{\ph+\pi_v}(1-d_w'(\xi-p_e))\,d\xi\ge-\nu_e|c_e|-C\omega_{L_0}(\ph)$. So $B_K\ge\sum_e\nu_e\min\{0,c_e\}-C\omega_{L_0}$. Moreover
\begin{align*}
B_K(\ph)-b_K(\ph)&=\sum_{e=vw}\Big(\int_{\ph+p_e}^{\ph+p_e+\pi_w}x_e'-\int_\ph^{\ph+\pi_v}x_e'\Big)\\
&=\sum_{v\in K}\int_\ph^{\ph+\pi_v}\Big(\sum_{e\in\into v\cap\Eg}x_e'(\xi+p_e)-\sum_{e\in\out v\cap\Eg}x_e'(\xi)\Big)d\xi=-\sum_{v\in K}\int_\ph^{\ph+\pi_v}\dv_vx' .
\end{align*}
Hence
\[
b_K(\ph)=B_K(\ph)+\sum_v\pi_v\dv_vy^\circ+\sum_v\int_\ph^{\ph+\pi_v}(\dv_vx'-\dv_vy^\circ)\ \ge\ lo_K-\eps_n(\ph),
\]
where the last integrals are estimated with~\eqref{eq:local}. The upper bound is obtained in the same way from the dual formula $hi_K=\sum_v\pi_v\dv_vy^\circ+\sum_e\nu_e\max\{0,c_e\}$ for a suitable $\pi$. If $K$ is trivial, we take the $\pi_v$ with $p_e=\pi_v-\pi_w$. Then $c_e=0$ for all $e$, $B_K=0$ and $lo_K=\sum_v\pi_v\dv_vy^\circ$.
\end{proof}

\section{The key lemma}\label{sec:key}

For a component $K\neq K_t$ we fix a node $v_0\in K$ and write $d_K:=d_{v_0}$. By~\eqref{eq:faces} and $\dist(d(\ph),\Ds)\to0$, the differences $d_v-d_{v_0}$, $v\in K$, are constant on $I_n^\Lambda$ up to $o(1)$.

\begin{lemma}\label{lem:key}
Let $K\ne K_t$ be a non-trivial component and $\eta,\eps>0$. For all sufficiently large $n$ and every $[\alpha,\beta]\subseteq I_n$:
\begin{enumerate}
\item[(a)] if $b_K\ge lo_K+\eta$ on $[\alpha,\beta]$, then $d_K(\beta)\ge d_K(\alpha)-\eps$;
\item[(b)] if $b_K\le hi_K-\eta$ on $[\alpha,\beta]$, then $d_K(\beta)\le d_K(\alpha)+\eps$.
\end{enumerate}
\end{lemma}

The idea is as follows. If $b_K$ stays above its minimum, the flow on $K$ can be modified into a flow $x'-z$ with the same total divergence, up to small errors, which stores less in the toll windows. By (F3) the actual flow $x'$ prefers arcs with zero slack and fills arcs with a queue. This gives an inequality between the two flows, and its evaluation shows that $d_K$ cannot have decreased.

\begin{proof}[Proof of (a)]
\textbf{Parameters.} Let $P_1$ be a constant of the network that exceeds all sums of shifts used below; these are sums of a bounded number of tolls. We choose, in this order, $\eta$, a margin $\mu=\mu(\eta)>0$, a large averaging length $T=T(\eta)\geq 1$, $\Lambda:=T+P_1$, a small $\eps_1=\eps_1(\eta,T)>0$, and then $n$ large. In this proof $C$ and $c$ may depend on $\eta$, but not on $T,\eps_1,n,\alpha,\beta$, unless we say so.

\textbf{Preparation.} On an interval of bounded length $d$ changes by $o(1)$ only. Hence we may cut off pieces of bounded length at both ends of $[\alpha,\beta]$, and if the length of $[\alpha,\beta]$ is less than a given bound, there is nothing to prove. By Lemma~\ref{lem:total}, among $\lceil C_2/\eps_1\rceil$ disjoint intervals of length $4\Lambda$ in $[\alpha,\beta]$, taken next to $\beta$, there is one on which $\sum_{e\notin\Eg} m_e$ increases by at most $\eps_1$. We move $\beta$ to the midpoint of this interval and replace $\alpha$ by $\alpha+2\Lambda$. So we may assume that
\begin{equation}\label{eq:prep}
b_K\ge lo_K+\eta\ \text{ on }[\alpha-2\Lambda,\beta+2\Lambda],\qquad \sum_{e\notin\Eg}\big(m_e(\beta+2\Lambda)-m_e(\beta-2\Lambda)\big)\le\eps_1 .
\end{equation}
Let
\[
J_d(\ph):=\int_{\ph-\Lambda}^{\ph+\Lambda}\sum_v|d_v'|,\qquad J_m(\ph):=\int_{\ph-\Lambda}^{\ph+\Lambda}\sum_{e\notin\Eg}m_e',\qquad J:=J_d+J_m .
\]
Then $J_d=o(1)$, $J_m\le C_2$, and $J_m(\ph)\le\eps_1$ if $|\ph-\beta|\le\Lambda$. By Fubini's theorem $\int_{I_n}J_m\le2\Lambda C_2$. By Lemma~\ref{lem:l2} the integral of $\sum_v|d_v'|^2$ over $I_n^\Lambda$ is $o(1)$, so by the Cauchy--Schwarz inequality
\begin{equation}\label{eq:squares}
\int_{I_n}J_d^2=o(1),\qquad\int_{I_n}|d_v'(\ph+\pi)|\,J_d(\ph)\,d\ph=o(1)\quad(|\pi|\le P_1).
\end{equation}
For a function $f$ we write $\tilde f(\ph):=\frac1T\int_0^Tf(\ph+\lambda)\,d\lambda$ for its forward average.

\textbf{Step 1: a modified flow.} We claim that, for $T$ large and then $n$ large, there are functions $z_e$, $e\in\Eg$ inside $K$, with $|z|\le C$, defined at distance at most $P_1$ from $[\alpha,\beta]$, such that there
\begin{gather}
0\le\tilde x_e'(\ph)-z_e(\ph)\le\nu_e\tilde r_w'(\ph-p_e)\qquad(e=vw),\label{eq:z1}\\
\dv_vz=0\ (v\in K\setminus\{v_0\}),\qquad \dv_{v_0}z(\ph)=H(\ph)-\frac1P\int_\ph^{\ph+P}H,\qquad|H|\le\frac CTJ,\label{eq:z2}\\
b^z(\ph):=\sum_e\int_\ph^{\ph+p_e}z_e\ \ge\ \tfrac12\eta_1,\qquad\eta_1:=\tfrac38\eta,\label{eq:z3}
\end{gather}
with a constant $P>0$ of the network.

Mixing a minimizer of $\sum p_ey_e$ over $Y_K$ with $y^\circ$ we find $\bar y\in Y_K$ with cost $b_0:=\sum_ep_e\bar y_e\le lo_K+\frac\eta4$ and $\mu\le\bar y_e\le\nu_e-\mu$ for all $e$, where $\mu>0$ depends on $\eta$ and the network. Let
\[
f_e:=\tilde x_e'-\bar y_e,\qquad \hat b:=\tilde b_K-b_0,\qquad\theta:=\eta_1/\hat b .
\]
By~\eqref{eq:prep}, $\frac34\eta\le\hat b\le C$ and so $c\le\theta\le\frac12$. Averaging~\eqref{eq:local} over a window of length $T$ we get $|\dv_v\tilde x'-\dv_vy^\circ|\le\frac CTJ$. All functions in this step are evaluated at arguments shifted by less than $P_1$ in total, and $\Lambda=T+P_1$, so here and below the bound holds with $J$ taken at the unshifted argument. With~\eqref{eq:bprime}, $|\hat b'|\le\frac CTJ$, and hence $|\theta'|\le\frac CTJ$. As $\dv_v\bar y=\dv_vy^\circ$,
\[
g_v:=\dv_v(\theta f)=\theta\,(\dv_v\tilde x'-\dv_vy^\circ)-\sum_{e\in\into v\cap\Eg}\big(\theta(\cdot+p_e)-\theta\big)f_e(\cdot+p_e),\qquad|g_v|\le\frac CTJ .
\]

We now correct the divergences. To \emph{send} an amount $a(\ph)$ along an arc $e=vw$ means to add $a(\ph)$ to the flow on $e$ at argument $\ph$; by~\eqref{eq:div} this adds $a(\ph)$ to $\dv_v$ at $\ph$ and $-a(\ph)$ to $\dv_w$ at $\ph-p_e$. We say that the amount goes from $(v,\ph)$ to $(w,\ph-p_e)$. Backwards, from $(w,\ph)$ to $(v,\ph+p_e)$, we add $-a(\ph)$ to the flow on $e$ at $\ph+p_e$. For every $v\in K\setminus\{v_0\}$ we send $-g_v(\ph)$ from $(v,\ph)$ along the path to $v_0$ in a fixed spanning tree of $K$. Let $\chi$ be the sum of these flows and $z^1:=\theta f+\chi$. Then $|\chi|\le\frac CTJ$, $\dv_vz^1=0$ for $v\ne v_0$, and $H:=\dv_{v_0}z^1$ is a sum of shifted $g_v$, so $|H|\le\frac CTJ$. Moreover
\begin{equation}\label{eq:bz1}
b^{z^1}(\ph)=\theta(\ph)\hat b(\ph)+O\big(\tfrac CTJ\big)=\eta_1+O\big(\tfrac CTJ\big),
\end{equation}
because $\sum_e\int_\ph^{\ph+p_e}f_e=\tilde b_K(\ph)-b_0=\hat b(\ph)$ and $\theta$ varies by at most $\frac CTJ$ on the windows.

Since $K$ is connected and non-trivial, there is a closed undirected walk $W$ in $K$ from $v_0$ to $v_0$ with positive signed toll sum $P$. Let $a(\ph):=(\eta_1-b^{z^1}(\ph))/P$, so $|a|\le\frac CTJ$, and send $a(\ph)$ along $W$ from $(v_0,\ph)$; it arrives at $(v_0,\ph-P)$. The resulting flow $\chi^2$ has divergence $0$ at all other nodes, and by~\eqref{eq:bprime}, applied to $z^1$,
\[
\dv_{v_0}\chi^2(\ph)=a(\ph)-a(\ph+P)=\frac1P\big(b^{z^1}(\ph+P)-b^{z^1}(\ph)\big)=-\frac1P\int_\ph^{\ph+P}H .
\]
The contributions of the arcs of $W$ to $b^{\chi^2}(\ph)$ are signed integrals of $a$ over consecutive intervals and add up to $\int_\ph^{\ph+P}a=O(\frac CTJ)$. Put $z:=z^1+\chi^2$. This gives~\eqref{eq:z2}, and $b^z=\eta_1+O(\frac CTJ)$.

For~\eqref{eq:z1} note that $\tilde x_e'-\theta f_e=(1-\theta)\tilde x_e'+\theta\bar y_e$ is at least $c\mu$ and, by (F3), at most
\[
(1-\theta)\nu_e\tilde r_w'(\ph-p_e)+\theta(\nu_e-\mu)\le\nu_e\tilde r_w'(\ph-p_e)-c\mu+C|1-\tilde r_w'(\ph-p_e)| ,
\]
and $|1-\tilde r_w'(\ph-p_e)|=\frac1T|d_w(\ph-p_e+T)-d_w(\ph-p_e)|=o(1)$. The corrections $\chi+\chi^2$ are at most $\frac CTJ\le\frac CT(C_2+o(1))$, where $C$ and $C_2$ do not depend on $T$. So for $T$ large, and then $n$ large, they are smaller than $c\mu/2$, and~\eqref{eq:z1} and~\eqref{eq:z3} hold.

\textbf{Step 2: a pointwise inequality.} For $e=vw\in\Eg$ let $S_e:=\sigma_e-q_e$. By (F3), $x_e'\sigma_e=0$ and $x_e'q_e=\nu_er_w'(\ph-p_e)q_e$. Let $y_e:=\tilde x_e'-z_e$, so that $0\le y_e\le\nu_e\tilde r_w'(\ph-p_e)$. Then
\begin{align*}
(x_e'-y_e)S_e&=-\big(\nu_e\tilde r_w'(\ph-p_e)-y_e\big)q_e-y_e\sigma_e-\nu_e(r_w'-\tilde r_w')(\ph-p_e)\,q_e\\
&\le\nu_e\,(d_w'-\tilde d_w')(\ph-p_e)\,q_e(\ph).
\end{align*}
We integrate over $[\alpha,\beta]$ and move the average to the other factor by a shift of the variable:
\[
\int_\alpha^\beta(d_w'-\tilde d_w')(\ph-p_e)q_e(\ph)\,d\ph=\frac1T\int_0^T\!\!\int_\alpha^\beta d_w'(\ph-p_e)\big(q_e(\ph)-q_e(\ph-\lambda)\big)\,d\ph\,d\lambda+o(1).
\]
The $o(1)$ comes from end pieces of length at most $T$, on which $\int|d_w'|=o(1)$ and $q_e$ is bounded. By~\eqref{eq:qsigma}, $|q_e(\ph)-q_e(\ph-\lambda)|\le CJ_d(\ph)$ for $0\le\lambda\le T$. So the right side is $o(1)$ by~\eqref{eq:squares}, and
\begin{equation}\label{eq:step2}
\int_\alpha^\beta\sum_e(x_e'-y_e)S_e\,d\ph\ \le\ o(1),
\end{equation}
with the sum over the arcs of $\Eg$ inside $K$.

\textbf{Step 3: evaluation.} Let $d^\circ$ be a point of $\Ds$ nearest to $d(\alpha)$ and $h_v(\ph):=d_v(\ph)-d_v^\circ$. Then $h_v(\alpha)=o(1)$, and $h_v=h_{v_0}+o(1)$ on $I_n^\Lambda$ for $v\in K$. As $d_v^\circ-d_w^\circ=\tau_e+p_e$ on $\Eg$, \eqref{eq:qsigma} gives $S_e(\ph)=-h_v(\ph)+h_w(\ph-p_e)$ for $e=vw$. For bounded functions $\psi_e$ on the arcs of $\Eg$ in $K$, a shift of the variable in the second term yields
\begin{gather}
\int_\alpha^\beta\sum_e\psi_eS_e=-\int_\alpha^\beta\sum_{v\in K}h_v\dv_v\psi\,d\ph+W_\psi(\alpha)-W_\psi(\beta),\label{eq:parts}\\
W_\psi(\ph):=\sum_{e=vw}\int_{\ph-p_e}^{\ph}\psi_e(\xi+p_e)h_w(\xi)\,d\xi=h_{v_0}(\ph)\,b^\psi(\ph)+o(1),\notag
\end{gather}
where $b^\psi(\ph):=\sum_e\int_\ph^{\ph+p_e}\psi_e$. Here $W_\psi(\alpha)=o(1)$. We use $x'-y=(x'-\tilde x')+z$ and apply~\eqref{eq:parts} to both parts.

\emph{The part $z$.} By~\eqref{eq:z2} and a shift of the variable, the integral on the right of~\eqref{eq:parts} equals
\[
\int_\alpha^\beta h_{v_0}\Big(H-\frac1P\int_0^PH(\cdot+\lambda)\,d\lambda\Big)d\ph=\int_\alpha^\beta H(\ph)\Big(h_{v_0}(\ph)-\frac1P\int_0^Ph_{v_0}(\ph-\lambda)\,d\lambda\Big)d\ph+\text{end terms}.
\]
The main part is at most $\frac CT\int_{I_n} J\,J_d\le\frac CT\big(\int_{I_n} J_d^2+\sup J_d\int_{I_n} J_m\big)=o(1)$. The end terms are integrals over intervals of length at most $P$. Near $\alpha$ they are $o(1)$, as $h_{v_0}=o(1)$ there. Near $\beta$ we have $h_{v_0}=h_{v_0}(\beta)+o(1)$ and $|H|\le\frac CT(\eps_1+o(1))$. Together,
\[
\int_\alpha^\beta\sum_ez_eS_e=-h_{v_0}(\beta)\,b^z(\beta)+O(\eps_1)\,|h_{v_0}(\beta)|+o(1).
\]

\emph{The part $x'-\tilde x'$.} Let $D_v:=\dv_vx'-\dv_vy^\circ$. Then $\dv_v(x'-\tilde x')=D_v-\tilde D_v$, and as before
\[
\int_\alpha^\beta h_v(D_v-\tilde D_v)\,d\ph=\int_\alpha^\beta D_v(\ph)\Big(h_v(\ph)-\frac1T\int_0^Th_v(\ph-\lambda)\,d\lambda\Big)d\ph+\text{end terms}.
\]
By~\eqref{eq:local}, $|D_v|$ is at most $C$ times a sum of shifted $|d_u'|$ and $m_e'$. The bracket is at most $J_d(\ph)$. So the main part is $o(1)$ by~\eqref{eq:squares}, Lemma~\ref{lem:total} and $\sup J_d=o(1)$. The end terms near $\alpha$ are $o(1)$. Near $\beta$ they are at most $(|h_{v_0}(\beta)|+o(1))\int_{\beta}^{\beta+T}|D_v|\le C(|h_{v_0}(\beta)|+o(1))(\eps_1+o(1))$. Finally $W_{x'-\tilde x'}(\beta)=h_{v_0}(\beta)(b_K-\tilde b_K)(\beta)+o(1)$, and $|b_K-\tilde b_K|(\beta)\le\int_\beta^{\beta+T}\sum_{v\in K}|D_v|\le C(\eps_1+o(1))$ by~\eqref{eq:bprime}. Hence
\[
\Big|\int_\alpha^\beta\sum_e(x_e'-\tilde x_e')S_e\Big|\le C\eps_1|h_{v_0}(\beta)|+o(1).
\]

\emph{Conclusion.} Adding both parts and using~\eqref{eq:step2},
\begin{equation}\label{eq:final}
-h_{v_0}(\beta)\,b^z(\beta)\ \le\ C\eps_1\,|h_{v_0}(\beta)|+o(1).
\end{equation}
Choose $\eps_1$ with $C\eps_1\le\eta_1/4$. If $h_{v_0}(\beta)<0$, then $b^z(\beta)\ge\eta_1/2$ gives $\frac{\eta_1}4|h_{v_0}(\beta)|\le o(1)$. So in all cases $h_{v_0}(\beta)\ge-o(1)$, that is, $d_K(\beta)\ge d_K(\alpha)-o(1)$.
\end{proof}

\begin{proof}[Proof of (b)]
We take $\bar y\in Y_K$ with cost $b_0\ge hi_K-\frac\eta4$ and the same margins. Now $-C\le\hat b\le-\frac34\eta$. We put $\theta:=-\eta_1/\hat b\in[c,\frac12]$, so that $\theta\hat b=-\eta_1$, and $a:=(-\eta_1-b^{z^1})/P$. All estimates of Step~1 remain valid, with $b^z\le-\frac12\eta_1$ in place of~\eqref{eq:z3}. Steps~2 and~3 do not change up to~\eqref{eq:final}. If $h_{v_0}(\beta)>0$, then~\eqref{eq:final} gives $\frac{\eta_1}4h_{v_0}(\beta)\le o(1)$. So $d_K(\beta)\le d_K(\alpha)+o(1)$.
\end{proof}

\section{Bounded variation and the limit curve}\label{sec:curve}

Let $\Pi$ be the finite set of all shifts $0$, $p_e$, $\pi_v$ and $\pi_v+p_e$, where $e\in E$ and the $\pi_v$ belong to trivial components. For $\ph\in I_n$ let $X(\ph)$ be the vector with the entries
\[
d_v(\ph)\ (v\in V),\qquad m_e^\pi(\ph):=m_e(\ph+\pi)-m_e(\ph_1^n)\quad(e\in\Ep\cup\Ez,\ \pi\in\Pi).
\]
Let $\Sigma(\ph)$ be the sum of all entries $m_e^\pi(\ph)$. By Lemma~\ref{lem:total}, $\Sigma$ increases by at most $C$ on $I_n$, and $X$ is bounded on $I_n$, uniformly in $n$.

\begin{lemma}\label{lem:variation}
There is a constant $C_3$ such that for every $\gamma>0$ and all $n\ge n(\gamma)$: if $t_0<t_1<\dots<t_j$ are in $I_n$ and $|X(t_i)-X(t_{i-1})|\ge\gamma$ for all $i$, then $\sum_{i=1}^j|X(t_i)-X(t_{i-1})|\le C_3$.
\end{lemma}
\begin{proof}
Write $\Delta_i$ for differences between $t_{i-1}$ and $t_i$. The entries $m_e^\pi$ are non-decreasing, and the sums of their increments are bounded. Let $\eps>0$.

\emph{Non-trivial components.} Let $\bar g>0$ be the smallest value of $hi_K-lo_K$ over the non-trivial $K\neq K_t$ and $\eta:=\bar g/4$. (If there is no such $K$, this part is empty.) Let $K$ be one of them. Equation~\eqref{eq:balance} with $k=\ind_K\in\mathcal L$ gives for any two times in $I_n$
\begin{equation}\label{eq:bvar}
|\Delta b_K|\le C_4\big(|\Delta d|+\Delta\Sigma\big)+o(1),
\end{equation}
where $C_4$ depends only on the network and $u_0$. We fix $\rho_0:=\bar g/(16C_4)$. Since $|\Delta d|\le2\rho$ on $I_n$, between a time with $b_K<lo_K+\eta$ and a time with $b_K>hi_K-\eta$ the function $\Sigma$ increases by at least $(\bar g/2-\bar g/8-o(1))/C_4\ge c$. As $\Sigma$ increases by at most $C$ in total, $I_n$ can be cut into at most $N_0$ consecutive intervals, with $N_0$ independent of $n$, such that none of them contains times of both kinds. On an interval without times of the first kind, $b_K\ge lo_K+\eta$, and by Lemma~\ref{lem:key}(a) $d_K$ decreases by at most $\eps$ between any two times if $n$ is large. So the sum of $|\Delta_id_K|$ over the steps inside this interval is at most $2\rho+2j'\eps$, where $j'$ is the number of these steps. An interval without times of the second kind is treated with Lemma~\ref{lem:key}(b). At most $N_0$ steps go from one interval to another, and each contributes at most $2\rho$. The other $d_v$, $v\in K$, have the same increments up to $o(1)$. So
\[
\sum_i\max_{v\in K}|\Delta_id_v|\le C+2j\eps+j\,o(1).
\]

\emph{Trivial components of non-idle nodes.} For such $K\neq K_t$ we insert~\eqref{eq:local} into~\eqref{eq:trivial}. The terms with $d'$ give increments of $d$ over bounded windows, which are $o(1)$, and the terms with $m'$ give differences $m_e(\ph+\pi_v)-m_e(\ph)$ and $m_e(\ph+\pi_v+p_e)-m_e(\ph+p_e)$, which are differences of entries of $X$. So
\begin{equation}\label{eq:btriv}
|\Delta b_K|\le C\,\Delta\Sigma+o(1).
\end{equation}
For two times in $I_n$ there is $k\in\mathcal L$ with $|\Delta d-k|=o(1)$, by~\eqref{eq:faces}. We split $k=k^{1}+k^{2}+k^{3}$ into the parts on non-trivial components, on trivial components of non-idle nodes, and on idle nodes; each part is in $\mathcal L$. By Lemma~\ref{lem:idle}(ii), $\form(k^2,k^3)=0$, so $\form(k^2,\Delta d)=\form(k^2,k^2)+\form(k^2,k^1)+o(1)|k^2|$. On the other hand, \eqref{eq:balance} with $k^2$ as test vector and~\eqref{eq:btriv} give $\form(k^2,\Delta d)\le C|k^2|(\Delta\Sigma+o(1))$. With Lemma~\ref{lem:idle}(iii), $c|k^2|^2\le C|k^2|\,(|k^1|+\Delta\Sigma+o(1))$, so
\[
|k^2|\le C(|k^1|+\Delta\Sigma)+o(1).
\]

\emph{Idle nodes.} All arcs that leave an idle node are in $\Ez$, and their queues are $o(1)$ by~\eqref{eq:smallq}. As in the proof of~\eqref{eq:min}, the Bellman equation~\eqref{eq:bellman}, applied along paths, and Lemma~\ref{lem:active} give for idle $v$
\begin{equation}\label{eq:idlemin}
d_v(\ph)=\min_Q\Big(\sum_{e\in Q}(\tau_e+p_e)+d_{w(Q)}(\ph)\Big)+o(1),
\end{equation}
where $Q$ runs over the simple paths from $v$ to a non-idle node $w(Q)$ whose other nodes are idle. Hence $|\Delta d_v|$ is at most the largest $|\Delta d_w|$, $w$ non-idle, plus $o(1)$. On $K_t$ we have $\Delta d=o(1)$.

Altogether $\sum_i|\Delta_iX|\le C+Cj\eps+j\,o(1)$ with constants independent of $\gamma$ and $\eps$. Since $j\gamma\le\sum_i|\Delta_iX|$, we choose $\eps=\gamma/(4C)$ and $n$ so large that the last term is at most $j\gamma/4$. Then $\sum_i|\Delta_iX|\le2C$.
\end{proof}

\paragraph{The limit curve.}
Let $\gamma>0$ and $n\ge n(\gamma)$. Put $t_0:=\ph_1^n$ and let $t_i$ be the first time after $t_{i-1}$ in $I_n$ with $|X(t_i)-X(t_{i-1})|=\gamma$, as long as there is one. By Lemma~\ref{lem:variation} this ends after at most $C_3/\gamma$ steps; we add $\ph_2^n$ as a last point. For $\ph\in[t_{i-1},t_i)$ let $s_n(\ph):=(i-1)\gamma$, and let $s_n(\ph_2^n)$ be the parameter of the last point. Let $X_n(s)$ be the piecewise linear curve with $X_n(i\gamma)=X(t_i)$. It is $1$-Lipschitz, its parameter interval has length at most $C_3+\gamma$, and $|X(\ph)-X_n(s_n(\ph))|\le\gamma$ for all $\ph\in I_n$. We choose $\gamma=\gamma_n\to0$ so slowly that $n\ge n(\gamma_n)$. By the theorem of Arzel\`a and Ascoli, a subsequence converges uniformly to a $1$-Lipschitz curve
\[
X(s)=\big(d(s),\,(m_e^\pi(s))_{e,\pi}\big),\qquad s\in[0,s^*],
\]
and then
\begin{equation}\label{eq:close}
\sup_{\ph\in I_n}|X(\ph)-X(s_n(\ph))|\to0
\end{equation}
(where $X(\cdot)$ is continued as a constant beyond $s^*$ if necessary). The functions $s_n$ are non-decreasing and their jumps are $\gamma_n\to0$. We have $d(0)=\bar d$, $|d(s^*)-\bar d|=\rho$, $d(s)\in\Ds$ for all $s$, and the $m_e^\pi(s)$ are non-decreasing. In particular $s^*>0$. By~\eqref{eq:balance} with $k=\ind_K$, $b_K(\ph)-b_K(\ph_1^n)$ is a linear function of $X(\ph)-X(\ph_1^n)$ up to $o(1)$. After passing to a further subsequence, for which the bounded numbers $b_K(\ph_1^n)$ converge, there are Lipschitz functions $b_K(s)$ with $\sup_{\ph\in I_n}|b_K(\ph)-b_K(s_n(\ph))|\to0$, for all $K\ne K_t$. Passing to the limit in~\eqref{eq:balance} and differentiating we get, for $k\in\mathcal L$ and almost every $s$,
\begin{equation}\label{eq:limitB}
\form(k,\dot d)=\sum_{K\ne K_t}k_K\dot b_K+\sum_{e=vw\notin\Eg}s_e\big(k_v\,\dot m_e^0-k_w\,\dot m_e^{p_e}\big).
\end{equation}

\section{End of the proof of Theorem~\ref{thm:conv}}\label{sec:end}

Let $Z$ be the set of all $s\in(0,s^*)$ at which $X$ and all $b_K$ are differentiable and $\dot d(s)\ne0$. We show that $Z$ has measure zero.

\emph{(i) No bursts at points of $Z$.} Let $s\in Z$, $\ph_n\in I_n$ with $s_n(\ph_n)\to s$, and let $\Lambda>0$ be fixed. Let $\ph_n^\pm$ be the end points of $[\ph_n-\Lambda,\ph_n+\Lambda]\cap I_n$. Along a subsequence $s_n(\ph_n^\pm)\to s_\pm$ with $s_-\le s\le s_+$. Every $s'\in[s_-,s_+]$ is a limit of $s_n(\ph_n')$ with $\ph_n'\in[\ph_n^-,\ph_n^+]$, since the jumps of $s_n$ tend to zero. As $d$ changes by $o(1)$ on a window of fixed length, \eqref{eq:close} gives $d(s')=d(s)$. If $s_-<s_+$, then $d$ is constant on an interval of positive length that contains $s$, and $\dot d(s)=0$, a contradiction. So $s_-=s_+=s$. As $0<s<s^*$, the points $\ph_n^\pm$ are not the end points of $I_n$ for large $n$, so the window is contained in $I_n$. By~\eqref{eq:close}, $X(\ph_n^+)-X(\ph_n^-)\to0$. Hence, for the whole sequence, the increase of $\sum_em_e$ on $[\ph_n-\Lambda,\ph_n+\Lambda]$ tends to $0$. This has two consequences for $s\in Z$:
\begin{gather}
m_e^\pi(s)=m_e^0(s)\qquad(e\in\Ep\cup\Ez,\ \pi\in\Pi),\label{eq:noburst}\\
lo_K\le b_K(s)\le hi_K\qquad(K\neq K_t).\label{eq:between}
\end{gather}
The second one follows from Lemma~\ref{lem:window}.

\emph{(ii) Accumulation points.} By Lebesgue's density theorem almost every point of $Z$ is a limit of points of $Z$ from both sides. Let $s$ be such a point. By~\eqref{eq:noburst} the differentiable function $m_e^{p_e}-m_e^0$ vanishes on $Z$, so $\dot m_e^{p_e}(s)=\dot m_e^0(s)=:\dot m_e$.

\emph{(iii) $\dot d_K(s)\,\dot b_K(s)=0$ for all $K\ne K_t$.} Here $\dot d_K$ is the common value of $\dot d_v(s)$, $v\in K$; note that $\dot d(s)\in\mathcal L$ by~\eqref{eq:faces}. If $K$ is trivial, then $b_K=lo_K$ on $Z$ by~\eqref{eq:between}, and $\dot b_K(s)=0$. Let $K$ be non-trivial and $\dot d_K(s)<0$. We claim $b_K(s)=lo_K$. Otherwise there are $\eta,\delta>0$ with $b_K>lo_K+2\eta$ on $(s-\delta,s+\delta)$. For large $n$ then $b_K(\ph)\ge lo_K+\eta$ for all $\ph$ in the interval $\{\ph\in I_n:|s_n(\ph)-s|<\delta\}$. By Lemma~\ref{lem:key}(a), for every $\eps>0$ and large $n$, $d_K$ decreases by at most $\eps$ between any two times of this interval. In the limit, $d_K(\cdot)$ is non-decreasing on $(s-\delta,s+\delta)$, which contradicts $\dot d_K(s)<0$. So $b_K(s)=lo_K$, while $b_K\ge lo_K$ on $Z$. As $s$ is a limit of points of $Z$ from both sides, $\dot b_K(s)=0$. If $\dot d_K(s)>0$, the same argument with Lemma~\ref{lem:key}(b) gives $b_K(s)=hi_K$ and $\dot b_K(s)=0$.

\emph{(iv) $\dot m_e\,\zeta_e(\dot d(s))=0$ for all $e\in\Ep\cup\Ez$.} By~\eqref{eq:affine}, $\zeta_e(\dot d(s))$ is the derivative at $s$ of $z_e(d(\cdot))\ge0$. If $\dot m_e>0$, then for every $\delta>0$ and all large $n$ the function $m_e$ increases on the set of times $\ph\in I_n$ with $|s_n(\ph)-s|<\delta$, and by~\eqref{eq:mzero} there is such a time with $z_e(\ph)=0$. By~\eqref{eq:qsigma}, \eqref{eq:omega} and~\eqref{eq:close} $z_e(\ph)=z_e(d(s_n(\ph)))+o(1)$. Letting $n\to\infty$ and $\delta\to0$ we get $z_e(d(s))=0$. This is a minimum at an interior point, so the derivative is zero.

\emph{Conclusion.} For almost every $s\in Z$ we put $k:=\dot d(s)\in\mathcal L$ in~\eqref{eq:limitB}. With (ii), (iii) and (iv),
\[
\form(\dot d,\dot d)=\sum_{K\ne K_t}\dot d_K\dot b_K+\sum_{e\notin\Eg}\zeta_e(\dot d)\,\dot m_e=0 .
\]
By Lemma~\ref{lem:idle}(i), $\dot d_v(s)=0$ for all non-idle $v$. For almost every $s\notin Z$ we have $\dot d(s)=0$ anyway. So $d_v(s)$ is constant on $[0,s^*]$ for every non-idle $v$, and by~\eqref{eq:idlemin} in the limit also for every idle $v$. This contradicts $|d(s^*)-d(0)|=\rho>0$. So $\Omega$ is a single point, and Theorem~\ref{thm:conv} is proved. \qed

\section{Consequences and remarks}\label{sec:remarks}

\begin{corollary}\label{cor:time}
Let $u_0\le\nuc$. In every tolled dynamic equilibrium the queue $z_e(\xi)$ of every arc converges to $\nu_eq_e^\infty$, and the cost $\tilde c_v(\xi)-\xi$ of a particle that leaves $v$ at time $\xi$ converges to $d_v^\infty$, as the network time $\xi\to\infty$. If the queues of an equilibrium are constant from some time on, their vector of delays is in $\Qs$.
\end{corollary}
\begin{proof}
By (F1), $r_v$ is an increasing bijection of $\R$, and its inverse is $\tilde c_v$ \cite[Corollary~A.3]{src}. With $\xi=r_v(\ph)$ we have $z_e(\xi)=\nu_eq_e(\ph)$ and $\tilde c_v(\xi)-\xi=d_v(\ph)$. The last statement is clear, since a constant function equals its limit.
\end{proof}

For $u_0<\nuc$ the last statement is part of \cite[Theorem~5.3]{src}. Theorem~\ref{thm:conv} also shows that the statements of \cite[Theorems~5.4 and~5.5]{src} hold for $u_0=\nuc$.

\begin{remark}[several optimal dual solutions]
If $\Qs$ is a single point, the limit is determined by the static problem, and for $u_0<\nuc$ this is contained in~\cite{src}. If $\Qs$ has more points, each equilibrium still has exactly one limit, but which point of $\Qs$ it is may depend on the whole history. In Example~\ref{ex:echo} it is the point $x=\frac38$ of the segment $\frac14\le x\le\frac54$, a value produced by the initial phase. The set $\Qs$ may be unbounded if $u_0=\nuc$ (Example~\ref{ex:links}); the proof of Theorem~\ref{thm:conv} only uses that $d(\ph)$ is bounded, not that $\Ds$ is.
\end{remark}

\begin{remark}[a simpler case]
Suppose that no undirected cycle of the network has signed sums $\sum\pm(\tau_e+p_e)=0$ and $\sum\pm p_e\ne0$. In $\Eg$ every undirected cycle has signed sum $\sum\pm(\tau_e+p_e)=0$, so every component is trivial, and Lemma~\ref{lem:key} is not needed. For given tolls this holds for all vectors $(\tau_e)$ outside finitely many hyperplanes.
\end{remark}

\section{Numerical checks}\label{sec:num}

Two short programs test the algebraic identities of the proof in exact rational arithmetic. The first one evaluates the local balance~\eqref{eq:local}, summed over the component $\{v,w\}$, along the equilibrium of \cite[Theorem~B.1]{src} at 599 sink times after $\ph_a$, and the formula of Lemma~\ref{lem:form} on random static flows. The second one tests, on random graphs with four nodes and random piecewise constant functions, formula~\eqref{eq:bprime}, formula~\eqref{eq:trivial} in the equivalent form $b_K(\ph)=\sum_{v\in K}\int_\ph^{\ph+\pi_v}\dv_vx'$, the construction of $z$ in Step~1 of Lemma~\ref{lem:key} (divergences and window flow), and the identity~\eqref{eq:parts}. All tested identities hold exactly. These checks concern the identities only; the limit arguments are proved on paper and are not machine-checked.

\section{Limits and open questions}\label{sec:open}

The proof gives no rate. It argues by contradiction along subsequences, and the constants in Lemma~\ref{lem:key} depend on tail integrals of $|d_v'|^2$ that are not quantified. In Example~\ref{ex:echo} the convergence is geometric; whether it is always geometric is open to our knowledge. It is also open how the limit in $\Qs$ depends on the data if $\Qs$ has more than one point. For $u_0>\nuc$ queues have to grow, and the natural question is whether their growth rates converge. Finally, we only treat one origin and one destination, constant tolls and constant inflow.

\section*{Use of AI}

The author chose the problems and is responsible for the content.

\end{document}